\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp extrapolation bounds for best-of-n accuracy with an imperfect verifier}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\title[Best-of-$n$ extrapolation]{Sharp extrapolation bounds for best-of-$n$ accuracy with an imperfect verifier}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfkeywords={best-of-n sampling, test-time scaling, verifier accuracy, moment problem, Chebyshev polynomials, extrapolation}}
\begin{document}
\begin{abstract}
Suppose the accuracy of a verifier choosing the highest score among
$n$ independent candidates is known for $n=1,\ldots,m$.
At $m+1$ the largest possible disagreement is $(m+1)4^{-m}$,
about $0.0137$ percentage points for $m=8$.
One pair of experiments maximizes disagreement at every later
budget. We determine the entire curve and its transition from zero
to one on the scale $m^2$. For arbitrary reported budgets two
binary score rules give all sharp envelopes. With bounded reporting
errors we obtain a minimax affine predictor and the sharp first-order
amplification of noise.
\end{abstract}
\maketitle

\section{The accuracy curve}

A task is drawn from a fixed population. Conditional on the task,
candidates are independent and identically distributed pairs of a real
score and a correctness bit. Select the highest score, breaking ties
uniformly, and let $A_n$ be the probability that the selected candidate
is correct among $n$ draws. This is a population accuracy. In particular,
success requires the verifier to select a correct answer even when
several answers are available. This differs from finite-pool
pass@$k$, which tests for any success in a sample without replacement.

Dorner et al.~\cite{roc} describe the role of the verifier ROC curve
and the difficulty of large-budget extrapolation. We determine the
entire sharp interval from finitely many accuracy observations. The
underlying problem is a moment problem with density bounded by one.
We include the sign-change argument from the theory of Tchebycheff
systems \cite{ks} to make clear why a single pair of experiments works
for every larger budget.

\begin{lemma}\label{lem:quantile}
The attainable sequences are precisely
\begin{equation}\label{eq:quantile}
          A_n=\int_0^1 n u^{n-1} r(u)\,du,\qquad 0\le r\le1,
\end{equation}
for measurable $r$.
\end{lemma}
\begin{proof}
With conditional score distribution function $F$, replace score $s$
by $U=F(s-)+V(F(s)-F(s-))$ using an independent uniform $V$ for
each draw. Conditional on the task, $U$ is uniform by the quantile
transform and its order implements the tie rule. A candidate at $u$
wins with probability $u^{n-1}$. Sum over the candidates and take $r$
to be the conditional probability of correctness given $U$, averaged
over the population. Conversely, one task with uniform score and
conditional Bernoulli mean $r(u)$ realizes \eqref{eq:quantile}.
\end{proof}

\section{Two simultaneous extremizers}

Fix integers $1\le n_1<\cdots<n_m$ and feasible values $a_i=A_{n_i}$.
A switch of a zero-one step function means an interior change of value,
ignoring null sets. Put $f_j(u)=j u^{j-1}$.

\begin{theorem}\label{thm:envelope}
There are two zero-one step functions $r_-,r_+$ with at most $m$
switches matching the data such that for every $k>n_m$
\[
     \int_0^1 f_k r_-\le A_k\le \int_0^1 f_k r_+.
\]
For interior data each has $m$ switches. The upper one ends in
$1$, the lower in $0$, and the constraints determine each uniquely
up to null sets with its prescribed ending. For boundary data the two
functions agree. Every intermediate value at any one budget is attainable.
\end{theorem}
\begin{proof}
The set of moment vectors is compact and convex by weak-star
compactness of $0\le r\le1$ in $L^\infty[0,1]$. It has full dimension
since the Gram matrix of the moment functions is nonsingular and we
can perturb $1/2$ slightly by their linear combinations. A nonzero
combination of $h$ distinct monomials has at most $h-1$ positive
zeros counted with multiplicity, by Descartes' rule.

At a boundary point a supporting linear functional gives a nonzero
combination $g$ of the $m$ functions. Its integral against $r$ is
maximized uniquely by $\mathbf1_{\{g>0\}}$ up to null sets. This
proves the boundary assertion.

For interior data maximize the moment at $k_0=n_m+1$. A supporting
hyperplane of the enlarged moment set at this upper endpoint gives a
polynomial
\[
              g=f_{k_0}-\sum_{i=1}^m c_i f_{n_i}
\]
whose positive set gives the optimizer. Indeed the upper moment is
a finite concave function of the data and has a supergradient in the
interior. There are at most $m$ switches. If there were $h<m$,
a nonzero combination of the first $h+1$ observed functions could be
chosen to vanish at the switches by homogeneous linear algebra.
These would be all its positive roots and simple. Choosing its sign
would expose the given data on the boundary, a contradiction.
Hence there are $m$ switches, with final value $1$ by the leading term.

Now fix any $k>n_m$. Interpolate $f_k$ at the same switches by a
combination of the $m$ observed functions. The interpolation matrix is
invertible by the zero count. The difference has precisely those $m$
simple positive roots and positive leading term. Its sign therefore
certifies the same maximizing set, uniquely, for $k$. The argument
also works for any proposed matching step function with those switch
counts and ending. Apply it to $1-r$ for the other endpoint and take
convex combinations for intermediate values.
\end{proof}

\begin{corollary}[Unreported intermediate budgets]\label{cor:gaps}
For any positive integer $k$ outside the reported list the same
pair gives the sharp endpoints, with their roles exchanged precisely
when $\#\{i:n_i>k\}$ is odd.
\end{corollary}
\begin{proof}
Only the interior case needs proof. As above subtract the interpolant
from $f_k$ at the $m$ switches of either extremizer. The resulting
polynomial has $m$ distinct positive roots and at most $m+1$ terms.
Descartes' rule forces every coefficient to be nonzero and their signs
to alternate in descending degree. Since the coefficient at degree
$k-1$ is positive, the sign at the right endpoint is
$(-1)^{\#\{i:n_i>k\}}$. Its signs on the remaining intervals follow
by alternation. Integrating against the candidate functions proves
the assertion.
\end{proof}

\begin{example}[Two reported accuracies]\label{ex:two}
Let $A_1=a\in(0,1)$ and $A_2=b$. Feasibility is equivalent to
$a^2\le b\le 2a-a^2$, by placing a set of length $a$ at the left or
right end and interpolating. Define
\[
  x=\frac{b-a^2}{2a},\qquad y=\frac{1-b-(1-a)^2}{2(1-a)}.
\]
The interval $[x,x+a]$ and the complement of $[y,y+1-a]$ match
both moments. Hence for every $k>2$,
\[
 (x+a)^k-x^k\ \le A_k\le\ 1-(y+1-a)^k+y^k .
\]
For $a=b=1/2$, the third accuracy lies between $13/32$ and $19/32$.
The very same two score rules have limiting accuracies zero and one.
\end{example}

\section{The cost of one more draw}

\begin{theorem}\label{thm:width}
For $m\ge1$, among all pairs of experiments agreeing at budgets
$1,\ldots,m$, the largest possible difference at budget $m+1$ is
$(m+1)4^{-m}$. It is attained when all the reported accuracies are
$1/2$.
\end{theorem}
\begin{proof}
Let $U_m$ be the Chebyshev polynomial given by
$U_m(\cos t)=\sin((m+1)t)/\sin t$. The polynomial
$P(u)=4^{-m}U_m(2u-1)$ is monic by the three-term recurrence.
The difference $h$ of the two conditional correctness functions
annihilates all polynomials of degree less than $m$ and satisfies
$|h|\le1$. Thus the difference in accuracy is bounded in modulus by
\[
 (m+1)\int_0^1|P(u)|\,du
   =\frac{m+1}{2\cdot 4^m}\int_0^\pi|\sin((m+1)t)|\,dt
   =\frac{m+1}{4^m}.
\]
For equality use the positive and negative sets of $P$. Their difference
$\operatorname{sgn} P$ has the required orthogonality. Under
$2u-1=\cos t$ the integrands, apart from the sign, are combinations
of $\sin(jt)$, $1\le j\le m$. The square wave
$\operatorname{sgn}\sin((m+1)t)$ has only frequencies that are odd
multiples of $m+1$, by periodicity and half-period antisymmetry.
Oddness of both factors gives orthogonality on $[0,\pi]$.
\end{proof}

\section{The extrapolation horizon}

Write $N=m+1$ and let $W_m(k)$ be the largest difference at budget
$k$ between experiments agreeing at $1,\ldots,m$.

\begin{theorem}\label{thm:horizon}
The two experiments giving equality in Theorem~\ref{thm:width}
attain $W_m(k)$ simultaneously for every $k\ge N$. One has
\begin{align}
 W_m(k)&=1+2\sum_{j=1}^{N-1}(-1)^j
                 \cos^{2k}\!\frac{j\pi}{2N}\label{eq:cos}\\
 &=\frac{2N}{4^k}\sum_{r\equiv N\pmod{2N}}\binom{2k}{k+r}.
                  \label{eq:positive}
\end{align}
The width increases strictly from $k=N-1$ onward. As $m\to\infty$
with $k/N^2\to\lambda$ it tends to
\[
 \begin{cases}
 0,&\lambda=0,\\
 1+2\displaystyle\sum_{j=1}^\infty(-1)^j
                        e^{-\pi^2\lambda j^2/4},&0<\lambda<\infty,\\
 1,&\lambda=\infty .
 \end{cases}
\]
\end{theorem}

\begin{proof}
The roots $u_j=\cos^2(j\pi/(2N))$, $1\le j<N$, are the switches of
$\operatorname{sgn}P$. Interpolate $f_k$ at these points by a polynomial
$q$ of degree less than $m$. The interpolation remainder has the sign
of $P$ on $(0,1)$ away from the switches since $f_k^{(m)}>0$ there.
Every admissible difference $h$ thus satisfies
\[
 \int f_kh=\int(f_k-q)h\le\int|f_k-q|=\int f_k\operatorname{sgn}P.
\]
Integrating over the successive intervals gives \eqref{eq:cos}.
Reflect the sum to $0\le j<2N$ and expand the cosine power using
complex exponentials. Summing the geometric progressions gives
\eqref{eq:positive}, with binomial coefficients zero outside their
usual range.

Let $p_k(j)$ be the mass at $j$ of a walk on $\mathbb Z/(2N)$ started
at zero with probabilities $1/4,1/2,1/4$ for increments $-1,0,1$.
By \eqref{eq:positive}, $W_m(k)=2Np_k(N)$, also for $1\le k<N$.
The differences $d_j=p_k(j)-p_k(j+1)$, $0\le j<N$, evolve by the
same averaging rule with $d_{-1}=-d_0$, $d_N=-d_{N-1}$ by symmetry.
The resulting matrix is nonnegative with positive diagonal and positive
adjacent entries. Starting at $(1,0,\ldots,0)$ gives $d_{N-1}>0$ at
each $k\ge N-1$. Now $p_{k+1}(N)-p_k(N)=d_{N-1}/2$.

For positive $\lambda$, including infinity, use
$\cos t\le e^{-t^2/2}$ on $[0,\pi/2]$ and dominated convergence
in \eqref{eq:cos}. For $\lambda=0$ use
\[
 4^{-k}\binom{2k}{k+r}\le C k^{-1/2} e^{-r^2/(2k)}
 \quad (|r|\le k).
\]
Indeed the central coefficient has the indicated prefactor by
Stirling's formula. The ratio to it for $r>0$ is the product of
$(k-j+1)/(k+j)$ for $1\le j\le r$. Bound its logarithm by summing
$-(2j-1)/(2k)$. In \eqref{eq:positive} this gives a bound of
$C'(N/\sqrt k)\sum_{j\ge0} e^{-(2j+1)^2N^2/(2k)}$, tending to zero.
\end{proof}

At $m=8$ the width at the ninth draw is $9/65536$, or about
$0.0137$ percentage points. At budget $81$ the same two experiments
differ by more than $0.83$ by \eqref{eq:cos}.

\section{Deterministic reporting errors}

Simultaneous sampling bands, as in \cite{audit}, can be inserted in
\eqref{eq:dual} below. For the design problem suppose the reported
numbers $y_i$ satisfy $|y_i-A_{n_i}|\le\delta_i$. Put $f=f_k$.

\begin{theorem}\label{thm:noise}
The smallest worst-case absolute error over all prediction rules is
\[
 \min_{c\in\mathbb R^m}\left\{\tfrac12
      \int_0^1\left|f-\sum_i c_i f_{n_i}\right|\,du+
                             \sum_i\delta_i|c_i|\right\}.
\]
A minimizer gives the predictor $1/2+\sum_i c_i(y_i-1/2)$.
For a fixed target budget, choosing the reported budgets adaptively
and deterministically from a finite menu with prescribed error radii
offers no improvement over the best fixed choice of the same length.
\end{theorem}
\begin{proof}
For the upper bound integrate the residual against $r-1/2$ and add
the reporting errors. The coefficient objective attains its minimum
since the distinct functions are independent. For the lower bound
return $1/2$ at every observation. Both $1/2+h$ and $1/2-h$ are then
feasible whenever $|h|\le1/2$ and
$|\int f_{n_i}h|\le\delta_i$. Half the separation of the targets has
supremum $\sup_h\int fh$ over this symmetric set. Applying compact
convex minimax as in \eqref{eq:dual}, now to the symmetric box and
$|h|\le1/2$, gives the displayed minimum. On this transcript any
deterministic adaptive rule follows a single fixed list, to which the
same lower bound applies. Repeated reports can be identical.
\end{proof}

\begin{corollary}\label{cor:amplification}
For $n_i=i$, $k=N$ and common reporting radius $\delta$, denote
the minimax error by $E(\delta)$. Write $T_N(\cos t)=\cos(Nt)$. Then
\[
 E(0)=\frac{N}{2\cdot4^{N-1}},\qquad
 E'(0+)=\frac{T_N(3)-1}{2\cdot4^{N-1}}-1.
\]
Thus the first-order cost of noise grows exponentially with $m$
even though the noiseless ambiguity decreases exponentially.
\end{corollary}
\begin{proof}
At zero noise the unique minimizing residual is $NP$. Indeed equality
in the integral bound against $\operatorname{sgn}P$ forces its sign,
hence all $m$ roots and the prescribed leading coefficient.
The coefficient minimizers for $\delta\downarrow0$ stay bounded by
coercivity at zero and converge to this unique vector $c^0$.
Comparing the two objective values at the two minimizers traps the
difference quotient between their $\ell^1$ norms. The coefficients
of $P$ alternate by positivity of its roots, so
\[
  \|c^0\|_1=N\int_0^1 |P(-u)|\,du-1
        =\frac{T_N(3)-T_N(1)}{2\cdot4^{N-1}}-1
\]
by $T_N'=NU_{N-1}$. Finally
$2T_N(3)=(3+\sqrt8)^N+(3-\sqrt8)^N$.
\end{proof}

\section{Interval data}

If simultaneous intervals $l_i\le A_{n_i}\le u_i$ are available, the
sharp upper bound for any bounded measurable test function $f$ in
place of $f_k$ is
\begin{equation}\label{eq:dual}
 \inf_{c\in\mathbb R^m}
 \left\{\sum_i\big(u_i(c_i)_+-l_i(-c_i)_+\big)
  +\int_0^1\left(f-\sum_i c_i f_{n_i}\right)_+du\right\},
\end{equation}
provided the data are feasible. Here $s_+=\max(s,0)$. To see this,
write $M(r)_i=\int f_{n_i} r$ and maximize over $0\le r\le1$ and
$z$ in the box the infimum over $c$ of
$\int fr+c\cdot(z-M(r))$. The infimum enforces equality. Compact
convex minimax \cite{sion} interchanges the two operations and gives
\eqref{eq:dual}. Negation gives the lower bound. Every trial $c$
certifies an upper bound, with polynomial integration between consecutive
roots for a difference of two budget accuracies. This bounds the gain
from an additional batch directly, preserving its shared verifier.


\begin{thebibliography}{9}\raggedright
\bibitem{roc} F. E. Dorner, Y. Chen, A. F. Cruz and F. Yang,
\emph{ROC-n-Reroll: How verifier imperfection affects test-time scaling},
International Conference on Learning Representations, 2026.
\bibitem{ks} S. Karlin and W. J. Studden, \emph{Tchebycheff Systems:
With Applications in Analysis and Statistics}, Interscience, 1966.
\bibitem{sion} M. Sion, \emph{On general minimax theorems}, Pacific
J. Math. \textbf{8} (1958), 171--176.
\bibitem{audit} S. Sarkar and S. Baichoo,
\emph{Cheap to draw, expensive to trust: Certifying test-time scaling curves},
\href{https://arxiv.org/abs/2609.40190}{arXiv:2609.40190}, 2026.
\end{thebibliography}
\end{document}